\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal draft lists and verification for speculative decoding with an uncertain target}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\title[Optimal draft lists for speculative decoding]{Optimal draft lists and verification for speculative decoding with an uncertain target}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfkeywords={speculative decoding, multi-draft verification, acceptance probability, majorization, optimal transport, weighted designs}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
A drafter chooses a random set of tokens before learning the target
distribution. For every permutation-invariant family of targets a
uniform subset of one of two adjacent sizes minimizes the worst
rejection probability at a given mean budget. For every exchangeable
draft law we construct an optimal verifier for each target by a
random priority order and one rejection step in $O(n\log n)$ time.
For an atom cap $1/r$ with integer $r\ge2$, weighted designs
characterize all minimax laws at positive integral budgets below the
threshold for certain acceptance.
\end{abstract}
\maketitle

\section{A list chosen before the target}

Let $[n]=\{1,\ldots,n\}$, let $\mathcal P$ be a nonempty family of
laws on $[n]$, and let $0\le b\le n$. A drafter fixes the law $\mu$
of a random set $S\subset[n]$ with $\mathbb E|S|\le b$. When the
target $P\in\mathcal P$ becomes available, the verifier may choose a
conditional law for $X$ given $S$ such that $X\sim P$ unconditionally.
The target may depend on $\mu$ but is fixed independently of the
realization of $S$. We seek
\[
 R_b=\inf_{\mu:\,\mathbb E_\mu|S|\le b}
     \sup_{P\in\mathcal P}\min_{\pi\in\Pi(\mu,P)}
                      \Pr_\pi\{X\notin S\},
\]
where $\Pi$ denotes the set of couplings. This is a one-step problem.
The optimal transport formulation for given drafts is used by
SpecTr \cite{spectr} and in multi-draft optimization \cite{tp}.
Here the design variable is the law of the whole list, chosen for
a family of subsequently revealed targets.

Let $P_{(1)}\ge\cdots\ge P_{(n)}$ be the ordered masses and put
\[
 M_j=\sup_{P\in\mathcal P}\sum_{i=1}^j P_{(i)},\qquad
 h_j(k)=\frac{\binom{n-j}{k}}{\binom nk},\quad 0\le k\le n.
\]
Take impossible binomial coefficients to be zero and extend $h_j$
linearly between consecutive integers.

\begin{theorem}\label{thm:lists}
If $\mathcal P$ is invariant under all permutations, then
\begin{equation}\label{eq:lists}
             R_b=\max_{0\le j\le n}\{M_j-1+h_j(b)\}.
\end{equation}
An optimal law chooses $K$ supported on $\lfloor b\rfloor,\lceil b\rceil$
with mean $b$, then chooses a uniform $K$-subset. This same law is
optimal for every permutation-invariant family.
\end{theorem}

\begin{proof}
For a fixed pair $(\mu,P)$ the minimum miss probability is
\begin{equation}\label{eq:cut}
          \max_{A\subset[n]}
          \{P(A)-1+\Pr_\mu(S\cap A=\varnothing)\}.
\end{equation}
Indeed, route mass from a source to tokens with capacities $P_i$,
from tokens to incident sets with infinite capacity, and from sets to
a sink with capacities $\mu(S)$. For source-side tokens $A$ the
cheapest cut costs $1-P(A)+\Pr_\mu(S\cap A\ne\varnothing)$.
The maximum flow \cite{ff} gives the largest mass on incident pairs,
since leftover margins can be coupled arbitrarily. This proves
\eqref{eq:cut}, including the empty-set cut.

Taking the supremum over targets gives a convex function of $\mu$.
Averaging $\mu$ over permutations cannot increase it and preserves
cost. The averaged list is uniform conditional on size $K$. Hence for
each $j$ the worst cut of that size has value $M_j-1+\mathbb E h_j(K)$.
For $j\ge1$,
\[
 h_j(k)-h_j(k+1)=\frac{\binom{n-k-1}{j-1}}{\binom nj}
                       \quad(0\le k<n),
\]
by interchanging the roles of the tested and sampled sets.
These differences are nonnegative and nonincreasing. Thus $h_j$ is
convex and nonincreasing, also true for $h_0=1$. Jensen's inequality
gives $\mathbb E h_j(K)\ge h_j(b)$ simultaneously, with equality for the
asserted law. Taking the worst cut proves \eqref{eq:lists}.
\end{proof}

\section{An atom cap and a direct verifier}

\begin{corollary}\label{cor:cap}
If $\mathcal P=\{P:P_i\le 1/r\}$ with $1\le r\le n$ integral,
then $R_b=h_r(b)$. In particular the least mean list size guaranteeing
certain acceptance is $n-r+1$.
\end{corollary}
\begin{proof}
Now $M_j=\min(j/r,1)$. As a function of the integer $j$ the sequence
$h_j(b)$ is convex and nonincreasing by the same binomial difference
identity with the roles reversed, followed by interpolation in $b$.
On $0\le j\le r$ the maximum is at an endpoint. The two values are
zero and $h_r(b)$, and beyond $r$ the expression decreases weakly.
The vanishing threshold follows from the binomial coefficient.
\end{proof}

Here is a verifier for the optimal law without a flow computation.
After learning $P$, partition $[0,r)$ into consecutive half-open
intervals of lengths $rP_i$. Independently of the draft take
$U$ uniform on $[0,1)$, and let $D$ be the labels of the intervals
containing
\[
                 U,\ U+1,\ \ldots,\ U+r-1 .
\]
These labels are distinct because each interval has length at most
one. Label $i$ appears with probability $rP_i$, by summing the
lengths intersected in the $r$ unit intervals. If $S\cap D$ is
nonempty choose $X$ uniformly in the intersection, otherwise uniformly
in $D$. Given $D$ the symmetry of the draft law makes $X$ uniform on
$D$. Thus $\Pr(X=i)=P_i$ and the miss probability is $h_r(b)$
for every admissible target. This verifier uses a linear scan of
cumulative weights and the list, with no enumeration of draft sets.

\begin{example}
For $n=8$, $r=4$ and $b=3$ the minimax miss probability is
$\binom43/\binom83=1/14$. With three independent uniform draft
tokens the corresponding worst miss is $1/8$. Indeed the avoidance
term becomes $(1-j/8)^3$ in \eqref{eq:cut}, and the same convexity
argument again puts a worst cut at $j=4$.
\end{example}

\section{A verifier for every target}

For an exchangeable draft set let $A_j$ be its probability of meeting
a specified $j$-set, $A_0=0$, and $a_j=A_j-A_{j-1}$. In a fixed
priority order, $a_j$ is the probability that position $j$ is the
first present. The $a_j$ decrease weakly by the binomial identity in
Theorem~\ref{thm:lists}. The hit probabilities can be tabulated once
from the size law. For the optimal law of that theorem the table takes
linear time by successive binomial ratios.

\begin{theorem}\label{thm:verify}
Given this table and any target $P$, an optimal verifier takes
$O(n\log n)$ arithmetic operations and comparisons, linear space and at
most $n-1$ random transpositions followed by a rejection step.
The minimum miss probability is
\[
 \Delta=\max_{0\le j\le n}\left(\sum_{i\le j}P_{(i)}-A_j\right).
\]
The construction allows random size, including empty drafts.
\end{theorem}

\begin{proof}
Sort $P$ decreasingly and use the sorted labels. The cut formula
\eqref{eq:cut} gives $\Delta$. We construct a random priority order,
using a dummy outcome when the draft is empty. Set $Z_0=0$ and
\[
 Z_j=\min(Z_{j-1}+P_j,A_j),\qquad z_j=Z_j-Z_{j-1}.
\]
Then $0\le z_j\le P_j$ and $Z_n=1-\Delta$ by induction on the
running maximum of the prefix deficits. The $z_j$ are nonincreasing.
When $z_j=P_j$ the next term is at most $P_{j+1}$.
Otherwise $Z_j=A_j$, $z_j\ge a_j$ and $z_{j+1}\le a_{j+1}$.

Choose $c\ge0$ so that $q_i=\max(z_i,c)$ has sum $A_n$, possible
because $Z_n\le A_n$. Its prefix sums stay below $A_j$. They
coincide with $Z_j$ at first and follow a straight line to $A_n$
thereafter, below the concave polygon of the $A_j$. Thus $a$
majorizes $q$.

Here is the needed random form of majorization \cite{hlp}.
With current decreasing list $a$ and desired decreasing list $q$
of equal mass and length at least two, take adjacent values
$a_j\ge q_1\ge a_{j+1}$, possible by majorization and equality of
totals. Randomly interchange them with probability giving the first
position of this pair expected value $q_1$, then move that position
to the front. Equal values need no coin. On the remaining positions
the expected weights are the original list with the pair replaced
by $a_j+a_{j+1}-q_1$, still in order. They majorize the tail of
$q$. For prefixes of length less than $j$ every retained entry
there is at least $q_1$. For longer prefixes subtract $q_1$
from the original comparison one index later. Recurse using
independent coins and the deterministic expected weights. The
permutations act linearly, so their product sends the original
weights to $q$ in expectation.

Apply these same permutations to the original rank labels, assigning
each output token the priority it receives. The coins are independent
of the proposed set. Thus the first present token $Y$ has masses $q_i$
and dummy mass $1-A_n$. When $Y=i$ with $q_i>0$, return $i$ with
probability $z_i/q_i$. On all other outcomes sample from
$(P-z)/\Delta$, omitting this step when $\Delta=0$. The marginal is
$P$ and the hit probability is at least $1-\Delta$, hence optimal.

The level $c$ is found by a scan. A balanced ordered tree holds the
remaining deterministic weights with their random rank labels. Break
ties by deterministic positions independently of those labels.
Finding the bracketing pair, assigning one label and reinserting the
other cost logarithmic time per token. A scan then finds the first
present token. The method specializes the transport formulation of
\cite{spectr,tp} to exchangeable sets without iterative optimization.
\end{proof}

\section{How many different lists are necessary?}

A random $l$-set is a weighted $r$-design if the probability of
containing a given $r$-set is independent of that set.

\begin{theorem}\label{thm:design}
Let $2\le r\le n$ and let the mean budget $k$ be an integer with
$1\le k\le n-r$. For the cap $P_i\le1/r$ a drafter is minimax if
and only if it has size $k$ almost surely and its complement is
a weighted $r$-design. In particular the uniform law is the only
optimizer when $k\le r$. In general every optimizer uses at least
\[
             \binom n{\min(k,\lfloor r/2\rfloor)}
\]
different lists, and one exists with at most $\binom nr$ lists.
\end{theorem}
\begin{proof}
Test a target uniform on each $r$-set $D$. The miss probability
is at least $\Pr(S\cap D=\varnothing)$. Its average lower bound
is $\mathbb E h_r(|S|)\ge h_r(k)$. The slopes of $h_r$ immediately
to the left and right of $k$ are distinct and the left slope
is negative by the binomial difference identity. A negative slope
strictly between them exposes $k$ alone, forcing $|S|=k$ almost
surely at equality. Each tested avoidance probability must then
equal $h_r(k)$.

Conversely summing over the $r$-sets containing a fixed $j$-set
for $j\le r$ gives the same avoidance law as uniform sampling at
all these orders. At higher orders avoidance is at most $h_r(k)$.
The cut argument of Corollary~\ref{cor:cap} gives sufficiency.
If $k\le r$, inclusion-exclusion now fixes the probability of
containing each $k$-set and hence its individual probability.

Put $t=\min(k,\lfloor r/2\rfloor)$, $l=n-k$.
In the vector indexed by $t$-sets mark those contained in $S^c$.
Its second moment matrix agrees with the uniform one since every
entry uses at most $2t$ points. It has full rank $\binom nt$.
Indeed suppose that $\sum_{D\subseteq B,\,|D|=t}c_D=0$ on every
$l$-set $B$, where $t\le\min(l,n-l)$. Subtract the equations for
$B=C\cup\{i\}$ and $B'=C\cup\{j\}$ for all $(l-1)$-sets $C$
avoiding $i,j$. Induction on $t$ in the remaining $n-2$ points
gives $c_{A\cup\{i\}}=c_{A\cup\{j\}}$ for every $(t-1)$-set $A$
avoiding both. The base $t=0$ is immediate. Thus all coefficients
are equal and the original equation makes them zero. The rank is
bounded by the support size. This is the inclusion-matrix argument
underlying the Fisher inequalities for designs \cite{rcw}.

Finally the uniform average of the incidence vectors on $r$-sets
lies in an affine hyperplane of coordinate sum $\binom lr$.
Carath\'eodory's theorem gives the stated upper bound.
\end{proof}

For $n=7,r=2,k=4$, take complements of the seven translates of
$\{0,1,3\}$ modulo seven. Every nonzero difference occurs once, so
every pair lies on one translate. Seven lists therefore suffice and
are necessary, compared with the $\binom74=35$ uniform possibilities.

\begin{corollary}\label{cor:allbudgets}
For $2\le r\le n$ and nonintegral $b<n-r+1$, a drafter is minimax
under the same cap if and only if its size is supported on the two
adjacent integers with mean $b$, its avoidance probability for every
$r$-set is $h_r(b)$, and for each $j<r$ every $j$-set has avoidance
probability at most $1-j/r+h_r(b)$. For $b\ge n-r+1$ minimaxity
among affordable laws means $|S|\ge n-r+1$ almost surely together
with the same bounds for $j<r$, now with $h_r(b)=0$. For $r=1$
at any budget it means all inclusion probabilities equal $b/n$.
\end{corollary}
\begin{proof}
In the first case the supporting line to $h_r$ at $b$ touches only
the interval of the two neighbouring integers. The preceding average
argument forces both the size law and equality of the $r$-set
probabilities. The remaining conditions are the cuts \eqref{eq:cut},
since larger sets are avoided less often. At zero risk every
$r$-set must be hit almost surely, equivalently $|S|\ge n-r+1$
almost surely. The smaller cuts are still required. For $r=1$
a worst target is a point mass at a least frequently included token.
Its inclusion probability is at most $b/n$, with equality precisely
when all are $b/n$.
\end{proof}

\section{Different token classes}

Let the alphabet consist of $d$ classes with sizes $n_c$. Assume only
that the target family is invariant under permutations within classes.
For a vector $j=(j_c)$ let $M_j$ be the supremum over targets of the
sum over classes of their $j_c$ largest masses in class $c$. Define
\[
 H(j,k)=\prod_{c=1}^d
               \frac{\binom{n_c-j_c}{k_c}}{\binom{n_c}{k_c}} .
\]

\begin{theorem}\label{thm:classes}
For a cost budget $B$ and costs $C(k)$ depending only on the counts,
the minimax miss probability is the minimum of $z$ subject to
\begin{align*}
 &\lambda_k\ge0,\qquad \sum_k\lambda_k=1,\qquad
                    \sum_k C(k)\lambda_k\le B,\\
 &z\ge M_j-1+\sum_k H(j,k)\lambda_k\qquad\text{for every }j.
\end{align*}
Both indices range over $\prod_c\{0,\ldots,n_c\}$. The statement
assumes a feasible budget. For fixed $d$ the numbers of variables
and constraints are polynomial in $n$.
\end{theorem}
\begin{proof}
Average over the product of the permutation groups. Conditional on
counts $k$, the invariant law is the uniform law on the product of the
subset spaces. Its avoidance probabilities equal $H(j,k)$. Group the
cuts in \eqref{eq:cut} by $j$. Conversely any feasible $\lambda$
implements that mixture.
\end{proof}

For example, if the only constraints on $P$ are per-token bounds
$l_c\le P_i\le u_c$ in class $c$, feasibility implies
\[
 M_j=\min\left(\sum_c j_c u_c,\ 1-\sum_c(n_c-j_c)l_c\right).
\]
Start at the lower bounds, fill the chosen tokens first and then fill
their complement. This computes all input coefficients without an
optimization over targets.

\section{A Shannon entropy constraint}

An ambiguity set can be given by a single diversity statistic. For
$0\le H\le\log n$ consider all targets of Shannon entropy at least $H$
in natural units. For $1\le j<n$ let
\[
 L_j(s)=-s\log(s/j)-(1-s)\log((1-s)/(n-j)),
\]
using continuous endpoint values. Then $M_j=1$ for $H\le\log j$.
Otherwise $M_j$ is the unique root of $L_j(s)=H$ on $[j/n,1]$.
Indeed, at fixed mass $s$ on a $j$-set, entropy is largest for
uniform probabilities within each of the two parts by concavity.
These two levels are in decreasing order for $s\ge j/n$, where
$L_j$ decreases strictly from $\log n$ to $\log j$. This proves
attainment as well as the upper bound. Thus \eqref{eq:lists} reduces
the entropy-constrained design to scalar equations.

For example take $n=4$, $H=\log3$ and two drafts. For $j\ge3$ the
cut value is zero. For $j=2$ it is at most $1/6$. For $j=1$,
$L_1(2/3)=\log3-(\log(4/3))/3<\log3$, so $M_1<2/3$
and the cut value is less than $1/6$. Hence two distinct uniform
drafts ensure at least $5/6$ acceptance for every such target using
an optimal coupling.

\section*{Support and depth under an atom cap}
Write $L_r(n,k,\varepsilon)$ for the smallest support of a law on
$k$-sets whose worst miss probability under $P_i\le1/r$ is at most
$h_r(k)+\varepsilon$. At $\varepsilon=0$ and $r=2t$ the two
bounds in Theorem~\ref{thm:design} have exponents $t$ and $2t$.
The rank obstruction \cite{rcw} survives unequal probabilities,
whereas the divisibility constraints of equal-weight designs
need not. Compare the existence theory of Kuperberg, Lovett and
Peled (arXiv:1302.4295).

\begin{slateconjecture}
For every fixed integer $t\ge1$ and $0<\eta<1/2$,
\[
 \max_{\eta n\le k\le(1-\eta)n} L_{2t}(n,k,0)=n^{t+o(1)}
 \qquad(n\to\infty).
\]
\end{slateconjecture}

\begin{slatequestion}
For even $n$ and $\alpha>0$, what is the limiting exponent
\[
 \lim_{\substack{n\to\infty\\2\mid n}}
 \frac{\log L_4(n,n/2,n^{-\alpha})}{\log n}
\]
as a function of $\alpha$?
The cut condition \eqref{eq:cut} imposes only upper bounds on
avoidance probabilities. How much can this asymmetry save over
approximating all four-point inclusion probabilities to the same
absolute tolerance?
\end{slatequestion}

\begin{slatequestion}
Fix $2\le r<n$ and $0<\delta<1$. A drafter now chooses a random
prefix-closed tree of words on $[n]$ of depth at most $h$. Every
subsequently specified law on $[n]^h$ with conditional token masses
at most $1/r$ at every positive-probability prefix must admit a
coupling with this tree that includes the whole word with probability
at least $1-\delta$. If $B_h(\delta)$ is the minimum expected number
of nonroot nodes, does
\[
                  (r/n)^h B_h(\delta)
\]
have a finite limit, and what is its value? This charges shared
prefixes only once, while requiring one coupling across all depths.
\end{slatequestion}

\end{document}